\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Perf}{\operatorname{Perf}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\HH}{\operatorname{HH}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Fuk}{\operatorname{Fuk}}
\newcommand{\bH}{\mathbb H}
\newcommand{\QH}{\operatorname{QH}}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\CO}{\operatorname{CO}}
\newcommand{\Dsg}{\mathrm D_{\rm sg}}
\newcommand{\ptcat}{\mathcal V}
\newcommand{\qgr}{\Gr_{\bH}}
\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\hypersetup{pdftitle={Quaternionic generators and mirror symmetry for Grassmannians of two-planes},pdfauthor={Christopher D. Long}}
\title{Quaternionic generators and mirror symmetry\\for Grassmannians of two-planes}
\author{Christopher D. Long}
\date{15 December 2026\\[3pt]{\small Revised 17 December 2026}}
\begin{document}
\maketitle
\begin{abstract}
For $X=\Gr(2,2m)$ we compute the length-zero closed--open map of $\mathbb H\mathbb P^{m-1}$. It identifies the full zero summand of small quantum cohomology with the self-Floer algebra of this brane. Combining generation at zero with the triangulation tori at nonzero critical values gives an abstract split-closed two-periodic equivalence between the monotone Fukaya category and the mirror singularity categories fibre by fibre for all $\Gr(2,n)$. More generally, the quaternionic Grassmannian $\qgr(k,m)$ detects precisely the quantum factors indexed by $k$ antipodal pairs. We determine when these exhaust the zero fibre.
\end{abstract}

\section{Statement and scope}
Use the standard monotone Kähler form and complex coefficients, normalized at $q=1$. Write $D^\pi\Fuk_\lambda(X)$ for the split-closed derived category of the monotone Fukaya category in curvature $\lambda$, with $\ZZ/2$ grading, zero background class and rank-one complex local systems, as in \cite{She,CGSS}. Set
\[
 \ptcat=\Perf_{\ZZ/2}(\C),\qquad
 \Dsg(Z)^\pi=\left(D^b\operatorname{Coh}(Z)/\Perf(Z)\right)^\pi,
\]
where $\pi$ denotes idempotent completion. Use the periodic structure for a hypersurface cut out by a function. Let $(Y,W)$ denote the Marsh--Rietsch mirror at $q=1$.

\begin{theorem}\label{main}
For every $n\ge3$ and every $\lambda\in\C$, there is a $\C$-linear two-periodic triangulated equivalence
\[
 D^\pi\Fuk_\lambda(\Gr(2,n))\simeq \Dsg(W^{-1}(\lambda))^\pi.
\]
At every nonzero critical value each category is equivalent to $\ptcat$. At zero both are zero for odd $n$. For $n=2m$ both are equivalent to $\ptcat^{\oplus m}$, and $\bH\mathbb P^{m-1}$ with its spin structure and trivial local system split-generates the Fukaya side at zero.
\end{theorem}

Castronovo--Gorsky--Simental--Speyer \cite[Theorem 7.2]{CGSS} prove the odd case. Their torus argument works at every nonzero critical value by the elementary observation in Section~\ref{torus}. For even $n$ the zero critical points miss every triangulation chart. We treat that fibre with the quaternionic real form. The point is to identify its full quantum support, which can be larger than a single character. We use the conventional complex, untwisted, monotone Floer package, including the compatibility of the length-zero map with the pearl model as in \cite[Sections 2.3 and 5.1]{Smith}. The Grassmannians are simply connected by the Schubert cell decomposition. The rank-one local systems used on tori can have arbitrary nonzero complex holonomies, as in \cite[Section 7]{CGSS}. Its nonvanishing was established more generally by Alizadeh--Atallah--Cant--Shang \cite[Proposition 17]{AACS}. Section~\ref{shortcut} gives an independent generation argument using a quantum unit of degree four.

\paragraph{Limits.} The equivalence is obtained through semisimple categories, with choices of simple objects. The family Floer transform, the coherent-sheaf comparison with a Fukaya--Seidel category and arbitrary Fanos are outside its scope. The proof uses the cited monotone Floer results. The equivalence need not be canonical or compatible with additional symmetries.

\section{The quaternionic closed--open calculation}\label{quat}
Let $1\le k<m$, $X=\Gr(2k,2m)$ and $L=\qgr(k,m)$. Write $U$ for the tautological complex bundle on $X$, $c_j=c_j(U^*)$ and $i:L\hookrightarrow X$. Let
\[
 \Omega=\{z\in\C:z^{2m}=-1\},\qquad
 \mathcal P=\{I\subset\Omega:|I|=2k,\ I=-I\}.
\]
We use the standard small quantum presentation at $q=1$. The algebra $\QH(X)$ is the function algebra on the $2k$-subsets $I$ of $\Omega$, with $c_j(I)=e_j(I)$ and $c_1(TX)(I)=2m\sum_{z\in I}z$. Here $e_j$ is elementary symmetric. Indeed the quantum complete symmetric relations say that $\prod_{z\in I}(t-z)$ divides $t^{2m}+1$. The resulting distinct evaluation characters already number $\binom{2m}{2k}=\dim H^*(X)$. See \cite[Section 3]{Karp} and \cite[Proposition 1.12]{Cas} for the root description and spectrum.

\begin{theorem}\label{support}
The length-zero closed--open homomorphism induces an isomorphism of unital algebras
\[
 \QH(X)/(c_1,c_3,\ldots,c_{2k-1})\ \xrightarrow{\ \sim\ }\ \HF^*(L,L).
\]
In particular $\HF^*(L,L)=\C^{\mathcal P}$ in even parity. The full split-closed subcategory generated by $L$ is equivalent to $\ptcat^{\oplus\binom{m}{k}}$.
\end{theorem}

\begin{proof}
An antiunitary $J$ on $\C^{2m}$ with $J^2=-1$ induces an anti-symplectic involution of $X$ whose fixed locus is $L$. The quaternionic Schubert cells have dimensions divisible by four, with one cell for each $k$-subset of an $m$-set. In particular $L$ is simply connected, has $\pi_2=0$ and is spin. The relative homotopy sequence identifies $\pi_2(X,L)$ with $\pi_2(X)$. The Maslov index of a sphere viewed as a relative class is twice its Chern number. Thus $L$ is monotone of minimal Maslov number $4m$, and has curvature zero.

The ordinary restriction $i^*:H^*(X)\to H^*(L)$ is onto. To see this, write $L=\operatorname{Sp}(m)/(\operatorname{Sp}(k)\times\operatorname{Sp}(m-k))$. The equal-rank cohomology presentation gives the polynomial algebra in the elementary symmetric functions in the squared roots of the two blocks, modulo positive-degree symmetric functions in all the squared roots. Indeed in the classifying-space fibration the invariant ring of the subgroup is finite free over that of the full group, so base change along the augmentation computes the fibre cohomology. For detail, the cohomology of $B\operatorname{Sp}(a)$ over $\C$ is the polynomial ring in the universal symplectic Chern classes in degrees $4,8,\ldots,4a$. On a maximal torus the corresponding complex bundle has weights $\pm t_j$, giving the asserted symmetric functions up to signs. The polynomial algebra in the $m$ squared roots is free over the full symmetric invariants by the symmetric polynomial basis theorem. Averaging over the block permutations makes their invariants a direct summand, so higher Tor vanishes in the fibre calculation. The classifying space of the full group is simply connected, hence the Eilenberg--Moore spectral sequence for this pullback converges, concentrated in Tor degree zero. The second block is eliminated by the total Chern class identity for the tautological bundle and its complement. The first block generators, up to signs, are $i^*c_{2j}$, while $i^*c_{2j-1}=0$ by symplectic self-duality.

Choose a perfect Morse function on $L$ with the quaternionic Schubert indices, for example the trace of a diagonal quaternionic Hermitian matrix with distinct generic real entries against the projection onto a plane. Critical planes are coordinate planes, and the Hessian in each off-diagonal quaternionic direction contributes zero or four to the index. All pearl generators are even, so the differential vanishes. In particular at the monotone specialization
\[
 \dim_\C\HF^*(L,L)=\binom{m}{k}.
\]
Use the degree calculation in \cite[Sections 2.3 and 5.1, Lemma 5.1]{Smith}. A positive-area term in the length-zero closed--open map on a class of degree $a$ has output degree $a-4m\ell$ with $\ell\ge1$. For $1\le j\le 2k$ the degree $2j$ of $c_j$ is strictly below $4m$. Hence $\CO^0_L(c_j)=i^*c_j$ in the perfect Morse model, and every odd-indexed Chern class maps to zero.

To check surjectivity it suffices to use these low-degree inputs. Filter the specialized Floer vector space by Morse degree at most $a$. The product preserves the increasing filtration in the sense $F_a F_b\subset F_{a+b}$, with cup product as leading part, since every positive-area contribution lowers the sum of degrees by a positive multiple of $4m$. For a homogeneous classical basis choose polynomials in the restrictions of the even-indexed Chern classes, homogeneous in cohomological degree. Their Floer evaluations have those basis elements as leading terms, so are linearly independent by descending degree. All evaluations lie in the image because the length-zero map is a unital algebra homomorphism \cite[Section 2]{She}. This proves surjectivity without needing a comparison on ambient input classes of degree at least $4m$.

The quotient by those odd-indexed classes is the function algebra on the subsets whose monic root polynomial is even. These are exactly the $\binom{m}{k}$ choices of $k$ antipodal pairs. Surjectivity and dimensions prove the claimed isomorphism.

In the split closure the primitive idempotents give summands $L_I$ with endomorphisms $\C$ in even parity and with zero graded morphisms between different summands. A strictly unital minimal model of these objects has only scalar identities and no higher operations. Thus their split-closed triangulated envelope is $\ptcat^{\oplus\binom{m}{k}}$.
\end{proof}

\begin{corollary}\label{gen}
If every size-$2k$ zero-sum subset of $\Omega$ is paired, $L$ split-generates $D^\pi\Fuk_0(X)$.
\end{corollary}
\begin{proof}
By the hypothesis, $\QH(X)_0=\C^{\mathcal P}$ as a summand of the function algebra. Its composition
\[
 \QH(X)_0\longrightarrow\HH^*(\{L\})\longrightarrow\HF^*(L,L)
\]
is the isomorphism in Theorem~\ref{support} restricted to the indicated summand. The second arrow is evaluation at length zero. Hence the first is injective. Apply Sheridan's generation criterion \cite[Corollary 2.18]{She}. This step uses the whole zero summand, even when it has repeated eigenvalue.
\end{proof}

For $k=1$ the hypothesis is automatic. Put $u=\CO^0_L(c_2)$. On a pair $\{z,-z\}$ its value is $-z^2$, giving
\[
 \HF^*(\bH\mathbb P^{m-1},\bH\mathbb P^{m-1})\cong
 \C[u]/(u^m-(-1)^{m+1}).
\]
This specializes to $u^2=-1$ for the Lagrangian four-sphere in $\Gr(2,4)$.

\section{A second proof by grading}\label{shortcut}
There is a shorter argument for the repeated eigenvalue in Theorem~\ref{main}. It avoids the comparison of the restriction map with the leading term of the pearl operation. It also applies to any brane with the required grading, regardless of the topology of the quaternionic real form.

\begin{proposition}\label{period}
In the monotone setting of Sheridan's generation criterion let $A=\QH(X)_\lambda$ have dimension $b>0$. Let $L$ be a brane of curvature $\lambda$ with $\HF(L,L)\ne0$. Suppose the length-zero map from $\QH(X)$ to this self-Floer algebra respects a cyclic grading $\ZZ/N$ with the unit in degree zero. If an invertible homogeneous quantum class $v$ has degree of additive order $b$ in $\ZZ/N$, then $L$ split-generates the curvature summand.
\end{proposition}
\begin{proof}
The element $u=\CO^0_L(v)$ is invertible by unitality. The elements $1,u,\ldots,u^{b-1}$ are nonzero in distinct degrees, hence independent. The map factors through the projection to $A$ by \cite[Proposition 2.9]{She}. Its rank is therefore both at least and at most $b$, so it is injective on $A$. Apply the factorization and generation argument of Corollary~\ref{gen}. The projection to $A$ itself need not preserve the cyclic grading.
\end{proof}

\par\smallskip\noindent\textbf{Application.} For $X=\Gr(2,2m)$ the class $v=c_2(U^*)$ takes the value $zw$ at each root pair $\{z,w\}$. These products never vanish, so $v$ is invertible. For $L=\bH\mathbb P^{m-1}$ retain the $\ZZ/(4m)$ grading on self-Floer cohomology before forgetting to parity. The disk grading and the ambient sphere grading agree modulo $4m$, since $N_L=2N_X=4m$ with $N_X$ the minimal Chern number. In particular the length-zero map preserves that grading even at unit weights, as in \cite[Section 4.1, Remark 4.2]{Smith}. The degree of $v$ is $4$, of additive order $m$. The zero eigenspace has dimension $m$. Nonvanishing follows already from \cite[Proposition 17]{AACS} or the even Morse generators above. Proposition~\ref{period} gives split-generation.

Since the self-Floer dimension is exactly $m$, the same argument again identifies the endomorphism algebra with $\QH(X)_0$. For each $\alpha$ satisfying $\alpha^m=(-1)^{m+1}$, the projector onto the corresponding simple summand is
\[
                  f_\alpha=\frac1m\sum_{j=0}^{m-1}\alpha^{-j}u^j .
\]
Evaluation at any other root gives zero by the geometric sum. The projectors live in the even part after passing to parity, which is why splitting them is compatible with the stated two-periodic category. We do not claim such a splitting by degree-zero idempotents in the finer cyclic grading.

\section{The nonzero fibres for two-planes}\label{torus}
Use the two-plane description of the dual Grassmannian, as in Nohara--Ueda \cite[(7.1)--(7.2)]{NU}. With Pl\"ucker subscripts interpreted as unordered pairs modulo $n$,
\[
 Y=\{p_{i,i+1}\ne0\text{ for all }i\}\subset\Gr(2,n),\qquad
 W=\sum_{i=1}^n\frac{p_{i,i+2}}{p_{i,i+1}}.
\]
Represent a point by a two-row matrix. Color vertex $i$ of the cyclic polygon by the line spanned by column $i$. Neighboring colors differ. A chord has nonzero Pl\"ucker coordinate exactly when its endpoint colors differ.

\begin{lemma}\label{chart}
Every point of $Y$ at which $W\ne0$ lies in a triangulation chart.
\end{lemma}
\begin{proof}
Two colors would alternate, giving $p_{i,i+2}=0$ for every $i$. With at least three colors we claim there is a triangulation all of whose edges have distinct endpoint colors. If some color occurs exactly once, take the fan at that vertex. Otherwise some vertex has two differently colored neighbors, since the opposite condition at every vertex would force period two. Remove that vertex, inserting the chord between its neighbors. The smaller polygon is properly colored and still has all the colors. Induction, ending at a triangle, proves the claim. The nonvanishing of precisely the required Pl\"ucker coordinates puts the point in the chart by \cite[(7.5), Theorem 7.2]{NU}.
\end{proof}

The Jacobi ring comparison of Marsh--Rietsch \cite[Proposition 9.2]{MR} identifies the critical scheme with the reduced quantum spectrum. In these coordinates the critical points have columns $(z^j,w^j)^{\top}$, $0\le j<n$, for unordered pairs of distinct roots of $t^n=-1$ \cite[Corollary 3.12]{Karp}. Their values are $n(z+w)$, either by direct substitution or by the quantum comparison. At the cyclic wrap, continuing the columns multiplies by $-1$, accounting for the reordered determinant. At zero the pair is antipodal, giving exactly two alternating colors, hence no triangulation chart can contain it.

For a fixed nonzero sum there is at most one unordered pair of unit complex numbers with that sum. Indeed their midpoint determines the perpendicular chord uniquely. Thus every nonzero critical value is simple. Every critical point is Morse, since the local Jacobian algebra has length one.

We use here the same torus input as in the odd case of \cite[Theorem 7.2]{CGSS}. The chart is an open immersion after quotienting the common Pl\"ucker scale. Its restriction preserves the local critical algebra and nondegeneracy. By Lemma~\ref{chart} each nonzero critical value is realized in a chart whose potential is the disk potential of a monotone torus \cite[Theorems 1.1 and 7.2]{NU}, \cite[Lemma 4.4]{Ex}. The corresponding complex local system gives nonzero Floer cohomology with Clifford algebra of rank $2(n-2)$, by the torus critical-point calculation used in \cite[proof of Theorem 7.2]{CGSS}. Sheridan's Corollaries 2.19 and 6.5 \cite{She} now give split-generation and the category $\ptcat$. The rank is even. The simplicity of the nonzero value is used only at the generation step.

\section{Comparison with singularity categories}\label{sing}
For clarity, consider a smooth affine complex $D$-fold $Y$ with a nonconstant regular function $W$ having finitely many critical points, all Morse, and assume $D$ is even. For any value $\lambda$ let $P_\lambda$ be its set of critical points. Then
\[
 \Dsg(W^{-1}(\lambda))^\pi\simeq\bigoplus_{p\in P_\lambda}\ptcat.
\]
Indeed the singularities of the fibre are exactly the points of $P_\lambda$. After idempotent completion the category is determined by their formal neighborhoods \cite[Theorem 2.10]{Orl}. The singularities are isolated. We can equivalently take the direct sum of the local completed matrix factorisation categories by \cite[Sections 4 and 5.4]{Dyc}, applied after separating the finitely many points. More explicitly, the completed singular neighbourhood is the disjoint union of the formal neighbourhoods of those points. Orlov's comparison applies to the fibre and to a disjoint union of affine quadrics with these same completions. Each scheme is separated, of finite type over $\C$, with enough locally free sheaves. The formal Morse lemma identifies each germ with the zero fibre of a nondegenerate quadratic form. The stabilized residue field is a generator on each factor with formal Clifford endomorphism algebra \cite[Sections 4 and 5.4--5.5]{Dyc}. A complex Clifford algebra of even rank is graded Morita equivalent to $\C$. In particular this argument takes place in the split closure and does not require global spinor bundles on the singular fibre.

\begin{proof}[Proof of Theorem~\ref{main}]
The open set $Y$ is affine, being the principal open of the product of the cyclic Pl\"ucker coordinates in a projective embedding. Its dimension is $2(n-2)$. Section~\ref{torus} and the preceding calculation prove the comparison at the nonzero critical values. A regular value has smooth fibre and zero singularity category. The Fukaya category there vanishes by \cite[Corollary 2.10]{She}. If $n$ is odd this includes zero. For $n=2m$ there are $m$ antipodal pairs, so at zero Corollary~\ref{gen} and Theorem~\ref{support} give precisely the required $m$ copies of $\ptcat$. Choose the simple summand indexed by a pair on the Fukaya side and send it to a simple spinor factor at the corresponding node. Extend by shifts, cones and summands. This constructs the claimed equivalence.
\end{proof}

\par\smallskip\noindent\textbf{A small example.} For $\Gr(2,4)$ the six quantum characters give four nonzero values $\pm4\sqrt{2}$ and $\pm4\sqrt{2}\,\mathrm i$, and two at zero. The latter are realized by the summands of $S^4=\bH\mathbb P^1$ cut out by $(1\pm\mathrm i u)/2$. They account for the two critical points missed by the Pl\"ucker charts in \cite[Example 3.13]{Karp}.

\par\smallskip\noindent\textbf{Higher ranks.} For $\Gr(2k,2m)$ the mirror again has even dimension, is smooth affine, and has reduced critical scheme by the same Jacobi ring comparison. The identification of critical values with $2m\sum_{z\in I}z$ follows from the quantum description \cite{MR,Cas}. Thus whenever the hypothesis of Corollary~\ref{gen} holds we obtain the complete zero-fibre equivalence. In the other cases the subcategory generated by $L$ still matches the direct sum of the paired local factors. This makes no assertion that an unpaired factor has a nonzero Fukaya category.

\section{Exactly when the quaternionic factors suffice}
For context, Cotti \cite{Cotti} studies coincidence of Grassmannian canonical coordinates. Lam and Leung \cite{LL} determine the possible weights of vanishing sums with repetitions. Here we need a different condition on the zero value with distinct roots, namely that every contributing subset be a union of antipodal pairs. We include the elementary relation argument to specify exactly the support restriction it uses.

Let $p$ be the least odd prime divisor of $m$, setting $p=\infty$ when $m$ is a power of two.
\begin{theorem}\label{threshold}
All zero-sum $2k$-subsets of the roots of $t^{2m}=-1$ are paired if and only if
\[
                   \min(k,m-k)<p.
\]
In this range the full zero-fibre comparison holds for $\Gr(2k,2m)$ and both sides are equivalent to $\ptcat^{\oplus\binom{m}{k}}$.
\end{theorem}

\begin{lemma}\label{sparse}
Let $b>1$ be odd with least prime factor $p$. A nonzero rational linear relation on the distinct $b$th roots of unity with support size less than $2p$ is a constant multiple of the sum over a coset of a prime-order subgroup. In particular its support is odd and has size at least $p$.
\end{lemma}
\begin{proof}
Induct on the number of prime factors with multiplicity. For prime $b$ this is the cyclotomic polynomial. If $q^2\mid b$, separate exponents modulo $q$. The powers $1,\zeta_b,\ldots,\zeta_b^{q-1}$ are independent over $\mathbb Q(\zeta_{b/q})$ by the cyclotomic degree ratio. Each row is a relation on the smaller group, with the same least prime factor. At most one row is nonempty by induction, giving the claim.

For squarefree composite $b$, write $b=q a$ with $q$ the largest prime. Group by the $q$-component using $\mu_b=\mu_q\times\mu_a$. The evaluations of the $q$ rows in $\mathbb Q(\zeta_a)$ are equal, since the minimal polynomial of $\zeta_q$ over this field is $1+\cdots+x^{q-1}$. If some row is empty, apply induction to the nonempty rows as before. Otherwise some row is a singleton by the support bound. If any row differs as a coefficient vector from that singleton, the difference is a nonzero relation and has support at least $p$ by induction or simply by size if its support is at least $2p$. Thus this row uses at least $p-1$ entries. The total is at least $(q-1)+(p-1)\ge2p$. This contradiction forces identical singleton rows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{threshold}]
Rotate all the roots by the same scalar so that they become $\mu_{2m}$. Complementation preserves both conditions, hence assume $k\le m/2$. Remove full antipodal pairs from a zero sum. There remain an even number of terms, with no antipodal pair. Write $2m=2^a b$ with $b$ odd. Express each remaining root uniquely as $\pm\zeta_{2^a}^j\eta$ with $0\le j<2^{a-1}$ and $\eta\in\mu_b$. The powers in this range are independent over $\mathbb Q(\zeta_b)$ by the degree formula. Each $j$ therefore yields a signed relation with distinct $\eta$ since no pair remains. If $b=1$, none is possible. Otherwise, when $k<p$, the total support is less than $2p$. Lemma~\ref{sparse} allows at most one nonempty row, and that row has odd size. This proves sufficiency.

Conversely if $p\le k\le m/2$, there are at least four cosets of $\mu_p$ in $\mu_{2m}$. Choose two distinct cosets which are not negatives of each other. Their union sums to zero, contains no pair and occupies $2p$ different antipodal pairs. Of the remaining $m-2p$ pairs choose $k-p$ complete pairs, possible since $m\ge k+p$. The result is an unpaired zero sum of size $2k$. The categorical conclusion follows from Section~\ref{sing}.
\end{proof}

\subsection*{Exact multiplicities for one odd prime}
Write $Z_{2m}(t)=\sum_I t^{|I|}$ over all zero-sum subsets of $\mu_{2m}$. If $m$ is a power of two, the same independence proof gives $Z_{2m}(t)=(1+t^2)^m$. If $m=2^a p^b$ with $p$ odd prime and $b\ge1$, then
\[
 Z_{2m}(t)=\left((1+t^2)^p+2t^p\right)^{m/p}.
\]
Indeed group the elements first by their $2$-primary coordinate modulo sign as above and then by the exponent of $\zeta_{p^b}$ modulo $p^{b-1}$. These rows separate by the degree formula over $\mathbb Q(\zeta_p)$. Each row has $p$ antipodal pairs and the signed multiplicities must be constant, since a rational relation on $\mu_p$ is constant. The zero pattern allows any choice of complete pairs. A nonzero pattern chooses exactly one element of each pair, with two common signs possible. There are $m/p$ independent rows. This proves the formula.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Grassmannian & Paired factors & All zero factors & Difference\\
\midrule
$\Gr(2,12)$ & 6 & 6 & 0\\
$\Gr(4,12)$ & 15 & 15 & 0\\
$\Gr(6,12)$ & 20 & 24 & 4\\
$\Gr(8,16)$ & 70 & 70 & 0\\
$\Gr(6,18)$ & 84 & 96 & 12\\
$\Gr(10,20)$ & 252 & 256 & 4\\
$\Gr(6,30)$ & 455 & 525 & 70\\
\bottomrule
\end{tabular}
\end{center}

\par\smallskip\noindent\textbf{The first missing factors.} In $\mu_{12}$ they are unions of two nonopposite cosets of $\mu_3$. Four cosets give six unordered choices, of which two are opposite. The remaining four account for the entire difference in $\Gr(6,12)$. They are natural targets for an additional brane construction.

\par\smallskip\noindent\textbf{Verification.} Our finite check computes sums in $\ZZ[x]/(\Phi_{2m})$ and matches the two antipodal halves. It checks the threshold in all 153 cases with $2\le m\le18$ and $1\le k<m$, tests the multiplicity polynomial whenever applicable, and checks the triangulation construction for 29,508 proper colorings and 629 periodic patterns. The computations are independent of the proofs and do not count holomorphic disks.

\section{Dependencies and references}
The length-zero closed--open calculation uses the product and restriction properties in the monotone pearl model. The passage from length zero to categorical generation uses the factorization through Hochschild cohomology, as in the proof of \cite[Corollary 2.19]{She}. It is important here that the upper bound on the support from the odd Chern classes is attained. Nonvanishing of $\HF(L,L)$ alone would give no such conclusion. All symplectic and algebraic comparisons are made at the same specialization of the quantum parameter. No Gamma-conjecture statement or generation claim for an arbitrary Fano is used.

\paragraph{Use of AI.} AI generated the manuscript text and assisted substantially with the mathematical arguments, literature search and computational checks. No human verification of the proofs is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}